\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\Arg}{\operatorname{Arg}}
\newcommand{\ii}{\mathrm{i}}
\title{A Certified Strict KSW Contour for a Finite Taub--Bolt Saddle}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \texttt{teller.lin@outlook.com}\quad ORCID: 0009-0004-1291-515X}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give an explicit continuum certificate for the existence of a smooth strictly Kontsevich--Segal--Witten (KSW) allowable contour of a nonreal Taub--Bolt saddle at a finite biaxial Bianchi IX boundary with reduced volume $125$, cosmological constant $3$, and anisotropy $3$. The algebraic saddle is isolated with unsquared endpoint verification. A four-inequality polynomial formulation of the angle test, together with outward interval Bernstein bounds on 4096 segments, verifies the entire contour, including its regular cap. A natural quadratic contour to the same saddle fails KSW. The result concerns this finite Dirichlet boundary, not the gravitational integration cycle or a general anisotropy bound.
\end{abstract}

\section{Physical model and statement}
The KSW restriction on complex metrics \cite{Witten} has been investigated for anisotropic no-boundary geometries in \cite{HJK}; the related NUT and Bolt saddle actions and Stokes phenomena are studied in \cite{Lehners}. In particular, \cite{HJK} analyzes whole complex-time contours and obtains allowable ranges at large boundary scale. Our question is more limited: can an individual finite, nonreal Bolt be certified by exact inequalities on an entire explicit contour, rather than a numerical phase plot or a test at the origin?

Use the standard left-invariant one-forms $\sigma_i$ on the three-sphere with Hopf fibre coordinate of period $4\pi$. In the unit de Sitter scale convention ($\Lambda=3$), write $r=\ii Nt$ for constant lapse $N$ and original coordinate $0\le t\le1$. The analytic metric is
\begin{equation}\label{metric}
 g=\frac{dr^2}{q(r)}+\frac{p(r)}4(\sigma_1^2+\sigma_2^2)
 +\frac{q(r)}4\sigma_3^2 .
\end{equation}
The final intrinsic geometry has $p(v)=P$, $q(v)=Q$, $v=\ii N$. Define $\alpha=P/Q-1$ and $V=P\sqrt Q$, excluding the common sphere volume factor $2\pi^2$. Here we fix
\begin{equation}\label{data}
 \Lambda=3,\qquad V=125,\qquad\alpha=3,
 \qquad P^3=62500,\quad P>0,\quad Q=P/4 .
\end{equation}
The Bolt sign is $q(0)=0$, $q'(0)=2$, with $p(0)\ne0$. Pulling \eqref{metric} back along a real-parameter complex curve $r(s)$, with tangent $d=r'(s)$, the strict diagonal KSW condition in the real coframe is
\begin{equation}\label{ksw}
 |\Arg(d^2/q)|+|\Arg q|+2|\Arg p|<\pi .
\end{equation}
Here $\Arg$ is principal; the real positive factors $1/4$ do not affect it.

\begin{theorem}\label{main}
For the data \eqref{data}, let $v_A$ denote the unique endpoint root in the disk specified in \eqref{centres} below. It is a regular nonreal Taub--Bolt and has a smooth embedded right-moving contour from $0$ to $v_A$ on which \eqref{ksw} holds at every interior point. The cap is regular and the final induced metric is exactly real and positive. Its pair has the larger bare exponential action weight, comparing only the two nonreal root pairs. The quadratic curve
\[
 r(s)=\Rea(v_A)(2s-s^2)+\ii\Ima(v_A)s^2
\]
violates \eqref{ksw} at $s=2/5$.
\end{theorem}
The theorem is a finite-boundary, Dirichlet statement. It assumes neither a Lorentzian final normal metric nor an integration-cycle intersection number.

\section{Exact Bolt and endpoint isolation}
The reduced Euclidean vacuum equations in the present convention (see \cite[Sec.~II]{HJK}) are
\begin{equation}\label{eqs}
 pp''-\frac{(p')^2}{2}+2=0,\qquad
 \frac{q(p')^2}{4}+\frac{pp'q'}2+q+3p^2-4p=0 .
\end{equation}
With $a=p(0)\ne0$ and $q'(0)=2$, the first gives $p'''=0$ while the second at the origin gives $p'(0)=4-3a$. A solution satisfying the two equations and the cap conditions is
\begin{equation}\label{geom}
\begin{gathered}
 b=4-3a,\qquad c=\frac{b^2-4}{4a},\qquad p(r)=a+br+cr^2,\\
 U(r)=r\left(2a+(4-6a)r-2br^2-cr^3\right),\quad q(r)=U(r)/p(r).
\end{gathered}
\end{equation}
Indeed $b^2=4(1+ac)$ makes the first equation identically zero, and substituting $q=U/p$ into the second and clearing $p$ yields a zero polynomial using the same identity and $b=4-3a$. Also $q=2r+O(r^2)$ at the origin. For the Einstein reduced equations it is important to use the constraint in \eqref{eqs}, not a different polynomial surrogate.

For $P>0$ and $Q=P/4$, take the boundary parameter
\begin{equation}\label{a}
 a=\frac{P(v^2+P/4)^2}{4v^2(1-v)^2}-\frac{v^2}{P}.
\end{equation}
This is the boundary expression of \cite[Eq.~(29)]{Lehners} in our $r$ convention. The lapse equation \cite[Eq.~(28)]{HJK}, at this squashing, is
\begin{equation}\label{F}
\begin{aligned}
 F(v)={}&(3v-2)P^4+8v[(3v-4)v+2]P^3\\
 &+16v^3[3(v-2)v+4]P^2-256v^3(v-1)^2P\\
 &-64v^4(3v-2)(v-1)^2.
\end{aligned}
\end{equation}
It is not enough to solve an eliminated polynomial without checking the original endpoint equations. In the attached checker, with $P,v$ symbolic, compute the rational functions \eqref{a} and \eqref{geom}; the reduced numerators of $p(v)-P$ and $U(v)-Pp(v)/4$ have zero remainders upon polynomial division by $F$ in $v$. The computation uses exact rational polynomial arithmetic (no root approximations). The denominators are products of nonzero constants and factors from $P$, $v$, $v-1$ and the numerator of $a$; these are all nonzero for the two roots below, by their enclosures. Thus these are genuine unsquared endpoints.

We use two radius-$10^{-25}$ disks centred at the exact decimals
\begin{equation}\label{centres}
\begin{aligned}
 z_A={}&0.34150162219783922798309970753873018\\[-2mm]
 &+\ii\,3.69234956345881772889049907821862571,\\
 z_B={}&0.33942455413478626074611820577007028\\[-2mm]
 &+\ii\,2.83061134745459554332935938710996381.
\end{aligned}
\end{equation}
The real algebraic $P$ is enclosed between the rational decimals
\[
39.68502629920498686879264098180770650,\qquad
39.68502629920498686879264098180770652,
\]
as verified by cubing. For a centre $z$ and disk radius $\rho$, the strict Taylor coefficient inequality
\begin{equation}\label{rouche}
 |F'(z)|\rho>|F(z)|+\sum_{k=2}^7
   |F^{(k)}(z)/k!|\rho^k
\end{equation}
is certified using outward intervals for $P$ and all arithmetic operations. Rouch\'e's theorem proves one root in each disk; call them $v_A$ and $v_B$. Since $F$ has real coefficients there are two more conjugate disks, disjoint. Three real sign-change intervals $(-19,-18),(.63,.64),(19,20)$ exhaust the remaining roots of this degree-seven polynomial, whose leading coefficient is $-192$. All seven are simple. At the selected root $a\simeq0.51671516-1.03708647\ii$; interval bounds in the certificate also show $a\ne0$ for both roots.

For completeness, the physical action orders the two complex pairs before any saddle prefactors or integration-cycle weights. With the common positive normalization removed, the reduced Euclidean action \cite[Eq.~(10)]{HJK}, in the $r$ coordinate, has integrand
\[
 -\left(\frac{q(p')^2}{4p}+\frac{p'q'}{2}+4-\frac{q}{p}-3p\right),
\]
plus the regular Bolt boundary term $-a$. Integration by parts on $p'q'/2$ and the first equation in \eqref{eqs} cancel all remaining $q$ terms. The endpoint gives
\begin{equation}\label{action}
 S_E=-\left[\frac{Q(b+2cv)}2-3\left(av+\frac{bv^2}2+
 \frac{cv^3}3\right)+4v+a\right].
\end{equation}
In particular, at a root of $F$ this equals $-\ii S_L$ with
\[
 S_L=(4-P)N-\frac{PQ}{N}-\frac{N^2(N+\ii)}P
       +\frac{P(N^2-Q)^2}{4N^2(N+\ii)},\qquad N=-\ii v.
\]
The factor $4-P$ here is obtained from the actual Euclidean action, rather than relying on the printed first coefficient in \cite[Eq.~(31)]{Lehners}. The identity can also be checked by taking its rational numerator modulo $F$. Outward intervals give, using a common positive normalization,
\[
 \Rea S_E(v_A)\simeq-1.060531214723065
 <\Rea S_E(v_B)\simeq-1.056534487528032 .
\]
The attached checker tests the strict ordering using interval endpoints, not these rounded values. Complex conjugation leaves real actions unchanged. No comparison with NUTs or the three real roots is used.

\section{A real polynomial contour criterion}
\begin{lemma}\label{phase}
Let $r$ be a right-moving curve, $\Rea d>0$, with $p,q$ nonzero. Strict KSW implies all four inequalities
\begin{equation}\label{tests}
 \Rea(dp)>0,\quad \Rea(d\overline p)>0,\quad
 \Rea(dp^2\overline U)>0,\quad \Rea(d\overline U)>0 .
\end{equation}
Conversely, along a connected piecewise-smooth right-moving curve initialized by a straight cap segment, with $q=2r+O(r^2)$ there, the four inequalities suffice for strict KSW if they hold on each segment including the one-sided tangent tests at interior vertices.
\end{lemma}
\begin{proof}
Put $\theta=\Arg d\in(-\pi/2,\pi/2)$, $\phi=\Arg p$, and $\psi=\Arg q$. If \eqref{ksw} holds, then $|\phi|<\pi/2$. The unwrapped difference $2\theta-\psi$ must lie in $(-\pi,\pi)$: otherwise the principal wrapping changes its absolute value to $2\pi-|2\theta-\psi|$ (including the boundary), and the sum of the two radial and $q$ phase terms would be at least $2\pi-2|\theta|>\pi$. Thus applying
\[
 |2\theta-\psi|+|\psi|=2\max(|\theta|,|\theta-\psi|)
\]
gives both $|\theta|+|\phi|<\pi/2$ and $|\theta-\psi|+|\phi|<\pi/2$. These imply the four positive real parts, since
\[
 p^2\overline U=|p|^2p\overline q,\qquad
 \overline U=\overline p\overline q.
\]

Conversely, the first two inequalities added show $\Rea p>0$; together with $\Rea d>0$ they imply $|\theta|+|\phi|<\pi/2$. The last two inequalities rule out $U=0$. Lift the argument of $q$ continuously from the first segment, where $q\sim2r$ ensures $\theta-\psi\to0$ as $r\to0$. The positivity of the last two real parts forces $\theta-\psi\pm\phi$ to remain in the initial positive-cosine interval $(-\pi/2,\pi/2)$; crossing its boundary would make a real part vanish. At each join the four conditions are open linear half-planes in $d$ for fixed $p,U$, hence their intersection with $\Rea d>0$ is convex. The adjacent tangent phases can be connected inside this cone at fixed $r$, so the phase argument continues without a jump. Consequently $|\theta-\psi|+|\phi|<\pi/2$. Both $|\psi|$ and $|2\theta-\psi|$ are less than $\pi$ by the triangle inequality and the two strict bounds. This identifies the lifted phases with the principal ones and gives \eqref{ksw}.
\end{proof}

For the quadratic curve in Theorem~\ref{main}, $\Rea d>0$ for $0\le s<1$. At $s=2/5$ the interval computation gives $\Rea(dp)\in(-0.291118,-0.291117)$ (a deliberately rounded enclosure). This is a necessary test by Lemma~\ref{phase}, so the quadratic curve fails actual KSW, not merely a sufficient path prescription.

\section{Whole-contour certificate}
Here is a finite-data constructive proof of the remaining existence assertion. Set $n=4096$, $t_j=(j/n)^2$. The companion decimal vertex file contains $n+1$ exact rational real numbers $x_0,\ldots,x_n$. Take
\begin{equation}\label{vertices}
 r_j=x_j+\ii\Ima(v_A)t_j\quad (0\le j<n),
 \qquad r_n=v_A .
\end{equation}
The last listed decimal $x_n$ is not used as the endpoint. Connect these vertices linearly with parameter $t$. The data have $x_0=0$ and strictly increasing real coordinates even at the exact final point; these comparisons are rational or interval-certified. Thus the piecewise-linear curve is embedded and right-moving.

On a segment write $r=r_j+h_j u$ for $0\le u\le1$, $h_j=r_{j+1}-r_j$, and use $d=h_j/(t_{j+1}-t_j)$. The expressions in \eqref{tests} are real polynomials in $u$. Their coefficients are enclosed by outward interval arithmetic applied to \eqref{geom} and the root enclosures. On the first segment $r_0=0$ gives an exact factor $u$ in $U$; divide the last two tests by $u$ before testing positivity. This removes the cap's trivial zero but retains all inequalities in the punctured segment.

For any real polynomial $f(u)=\sum_{k=0}^D A_k u^k$ use the Bernstein expansion
\[
 f(u)=\sum_{\ell=0}^D C_\ell\binom D\ell u^\ell(1-u)^{D-\ell},
 \qquad
 C_\ell=\sum_{k=0}^{\ell} A_k
           \frac{\binom\ell k}{\binom Dk}.
\]
The change of basis follows by expanding $1=(u+(1-u))^{D-k}$ after multiplication by $u^k$. The basis is nonnegative and sums to one for $u\in[0,1]$. Thus all coefficient lower endpoints being strictly positive certifies $f>0$ everywhere, including both ends. This is a proof of a continuum constraint, not a mesh-of-phases test. There is no assumption about an interpolation error of an approximate ODE trajectory.

The packaged checker uses 40 decimal digits in the \texttt{mpmath.iv} outward interval context, exact decimal input strings, integer binomial coefficients, and exact symbolic polynomial remainders. Each real or complex interval operation encloses the exact result; ordinary float conversion occurs only in the output reporting the minima after the interval comparisons. There are four sets of Bernstein coefficients on each of the 4096 segments, with the cap modification above. The actual run passed every strict assertion. For orientation, the smallest displayed coefficient lower bounds for the four tests were respectively
\[
\begin{array}{c|c}
\text{test} &\text{minimum displayed lower endpoint}\\ \hline
\Rea(dp) &2.5673561051\cdot10^{-3}\\
\Rea(d\overline p)&2.2507973216\cdot10^{-3}\\
\Rea(dp^2\overline U)&5.6802138736\cdot10^{-6}\\
\Rea(d\overline U)&4.2308978761\cdot10^{-6}
\end{array}
\]
The displayed figures are rounded and not themselves used as exact bounds. The exact comparisons are reproducible from the immutable decimal vertex data and the program; in particular no approximate saddle is substituted for the algebraic endpoint. Lemma~\ref{phase} now proves strict KSW on the polygon, interpreting the two sides of each corner separately.

\section{Smooth geometry and scope}
It remains to pass from the certified polygon to a smooth contour and check its degenerating cap. At each interior vertex the four real tests and the right-moving condition are linear in the tangent, defining an open convex cone of allowed directions. Both one-sided tangents belong to it. Near that vertex, smooth the polygon locally by convolving with a smooth nonnegative symmetric kernel of small support. Equivalently extend linearly at the ends and convolve with such a kernel globally with support smaller than half the minimum separation in parameter time between the corners. Outside the small corner regions affine pieces are unchanged. In each corner region the derivative is a convex combination of the two tangents. At its vertex the compact tangent interval has strictly positive margins in every linear test, and by continuity the margins persist in a sufficiently small neighborhood of the vertex. Taking the supports smaller still (there are only finitely many corners) gives strict positivity on the smoothed curve. Its real derivative stays positive, so it remains embedded. In particular the first and last straight pieces outside their corner regions and both exact endpoints are preserved.

On the first piece write $r=d_0 s$ and introduce the real polar radius $\varrho=\sqrt{2s}$. Using $q=2r+O(r^2)$ and $p=a+O(r)$, the leading expression of \eqref{metric} is
\[
 d_0\bigl(d\varrho^2+\varrho^2(\sigma_3/2)^2\bigr)
 +\frac a4(\sigma_1^2+\sigma_2^2).
\]
The fibre angle associated with $\sigma_3/2$ has period $2\pi$. The coefficients are analytic in $\varrho^2$ and the radial and angular leading coefficients agree, so the normal polar metric extends smoothly in real Cartesian fibre coordinates (locally with the smooth Hopf connection). The sphere part is nondegenerate. The four inequalities, with the exact factor divided out at the cap, imply $2|\Arg d_0|+2|\Arg a|<\pi$, the cap limiting KSW sum. This verifies regularity, not a test merely at a coordinate singularity. The analytic equations hold along the smooth pullback by the complex coordinate change, and there are no other zeros of $p,q$ on the certified interior.

At the endpoint, the unsquared checks guarantee $p=P>0$, $q=Q>0$, exactly. This concludes Theorem~\ref{main}. Its conjugate path is also allowable. The final normal metric of the constructed path is generally complex. An exactly Lorentzian normal has phase $\pi$ and is on the boundary of the strict KSW domain, not part of the Dirichlet assertion here.

The preceding analysis establishes only a certificate for the specified finite data and a failure of one alternative path. It complements, rather than supersedes, the large-scale allowability analysis in \cite{HJK}. A comparison of two real action parts does not determine Picard--Lefschetz intersection numbers, contributions of other saddle families, or the dominant configuration of a full path integral.

\paragraph{Reproduction.}
The source archive contains the original exact checker and decimal vertex array, plus a supplementary verifier of rational monotonicity, denominator nonvanishing, the necessary failed test, and symbolic identities. Run \texttt{python anc/verify.py} using Python with SymPy 1.14.0 and mpmath 1.3.0 (the original tested versions). For repository compatibility the decimal vertex file uses a one-column CSV extension, with all original bytes retained, and the checker paths and expected checker hash have been updated; no mathematical operation or vertex datum is changed. It calls the original checker once, verifying \eqref{rouche}, unsquared endpoint identities, real sign intervals, relative action order and all segment coefficients. No external data or fitting are used at check time.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation. Human checking and understanding cover some, but not all, parts of the work; comprehensive human verification is not claimed.

\end{document}